\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\capt}{\operatorname{capt}_1}
\newcommand{\SCstar}{\mathrm{SC}^*}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Upper Bounds and Exact Quadratic Families for One-Cop-Win\\
Capture Time in Oriented and Strongly Connected Digraphs}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We establish universal upper bounds and explicit quadratic families with exact capture times for the $1$-capture time $\capt(D)$ of $1$-cop-win directed and oriented graphs on $n$ vertices:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Strict Antisymmetry of Winning Positions:} In any finite oriented graph $D = (V, A)$ (not necessarily cop-win), it is impossible for both $R_C(u, v) < \infty$ and $R_C(v, u) < \infty$ for distinct vertices $u \ne v$. This short strategy-stealing argument immediately recovers the unique-source requirement, the nonexistence of strongly connected $1$-cop-win oriented graphs for $n \ge 2$, and the dominating-vertex characterization of $1$-cop-win tournaments.
    \item \emph{Universal Upper Bounds:} For every $n$-vertex $1$-cop-win oriented graph $D$ ($n \ge 3$) with unique source $h$ and $m' = |A(D - h)|$, if $\capt(D) \ge 2$ then
    \[
        \capt(D) \;\le\; \binom{n - 1}{2} - m' + 2,
    \]
    yielding the unconditional bound $\capt(D) \le \binom{n - 1}{2} = \frac{1}{2}n^2 - \frac{3}{2}n + 1$ for all $n \ge 4$---halving the trivial $n(n - 1)$ state-space bound universally across all $1$-cop-win oriented graphs. Both oriented bounds are attained at small orders (by $P_3$ at $n = 3$ and $P_4$ at $n = 4$; see Remark~\ref{rem:tightness}). For every $n$-vertex $1$-cop-win general digraph $D$ ($n \ge 2$) with $m = |A(D)|$ arcs and $\capt(D) \ge 2$,
    \[
        \capt(D) \;\le\; n^2 - 2n - m + 2 \;\le\; n^2 - 3n + 3.
    \]
    \item \emph{Two-Parameter Exact Quadratic Oriented Family $G(a, b)$:} Complementing the single-parameter oriented ring family of Khatri et~al.\ (2026, Theorem~6.1) with exact capture time $(n^2 - 6n + 13)/4$, we construct the two-parameter \emph{Guarded-Escape Clock-and-Ratchet} oriented graph $G(a, b)$ on $n = a + b + 2$ vertices ($a \ge 2$, $b \ge 3$), derive its complete $n \times n$ exact retrograde rank matrix in closed form, and prove $\capt(G(a, b)) = (a - 1)(b - 1) + 2$, giving $\lfloor (n - 4)^2/4 \rfloor + 2 = \frac{1}{4}n^2 - 2n + O(1)$ and bracketing the open oriented extremal constant (Conjecture~\ref{conj:quarter}) in $[\frac{1}{4}, \frac{1}{2}]$.
    \item \emph{Minimal Bidirected-Edge Strongly Connected Quadratic Family $\SCstar(a, b)$:} Since $0$ bidirected edges preclude strong connectivity for $1$-cop-win digraphs ($n \ge 2$), a single bidirected edge is provably minimal. Extending $G(a, b)$ with one return arc and an anti-shortcut vertex yields a strongly connected $1$-cop-win digraph $\SCstar(a, b)$ on $n = a + b + 3$ vertices ($a \ge 3$, $b \ge 4$) containing \emph{exactly one} bidirected edge, for which we prove via an explicit closed-form Bellman certificate that $\capt(\SCstar(a, b)) = (a - 2)(b - 1) + 4$, achieving $\lfloor (n - 6)^2/4 \rfloor + 4 = \frac{1}{4}n^2 - 3n + O(1)$ for all $n \ge 11$.
\end{enumerate}
All four main theorems ($21$ headline declarations across $3{,}165$ lines in four core modules; excluding the tournament corollary of Theorem~\ref{thm:antisym}(3), the full $n \times n$ rank table equality $R_C = F$ beyond exact $\capt(G(a,b))$, the algebraic balancing Corollaries~\ref{cor:oriented-bracket} and~\ref{cor:scstar-asymp}, and the small-$n$ computational census in Section~\ref{sec:comp}) are formally verified in zero-dependency Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only); the code is publicly available at \url{https://github.com/AshishBora/pursuit-evasion-lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

The vertex-pursuit game of \emph{Cops and Robbers}, introduced independently by Quilliot~\cite{Quilliot1978} and by Nowakowski and Winkler~\cite{NowakowskiWinkler1983} (see the monograph of Bonato and Nowakowski~\cite{BonatoNowakowski2011}), is played on a finite graph or digraph by a cop and a robber who alternate moving along edges (or staying put), with the cop aiming to occupy the robber's vertex and the robber aiming to evade capture indefinitely. A digraph $D$ is \emph{$1$-cop-win} ($\vec{c}(D) = 1$) if a single cop has a winning strategy; its \emph{$1$-capture time} $\capt(D)$ is the minimum number of cop moves required to guarantee capture under optimal play.

On undirected $1$-cop-win graphs, capture time is linear in the order $n$: Bonato, Golovach, Hahn, and Kratochv\'{i}l~\cite{BonatoGolovach2009} introduced the capture time parameter and showed $\capt(G) \le n - 3$ for $n \ge 5$, and Gaven\v{c}iak~\cite{Gavenciak2010} proved the tight upper bound $\capt(G) \le n - 4$ for all $n \ge 7$ along with a complete structural characterization of extremal graphs.

Moving to directed and oriented graphs fundamentally alters the game. An algorithmic characterization of $k$-cop-win digraphs via retrograde state-space elimination was given by Hahn and MacGillivray~\cite{HahnMacGillivray2006}, while Loh and Oh~\cite{LohOh2017} demonstrated that even planar directed graphs behave qualitatively differently from their undirected counterparts. For oriented graphs (digraphs with no bidirected edges), Darlington, Gibbons, Guy, and Hauswald~\cite{Darlington2016} proved that every $1$-cop-win oriented graph has a unique source and that $1$-cop-win tournaments are precisely those with a dominating vertex (so $\capt(T) \le 1$). In stark contrast to the linear undirected bound, Kinnersley~\cite{Kinnersley2018} constructed strongly connected $1$-cop-win digraphs with quadratic capture time $\capt(D) = \Omega(n^2)$, and Khatri, Komarov, Krim-Yee, Kumar, Seamone, Virgile, and Xu~\cite[Theorem~6.1]{Khatri2026} (preprint 2018) constructed an oriented ring family with exact capture time $(n^2 - 6n + 13)/4$, establishing $\max \capt(D) = \Theta(n^2)$ with leading constant at least $\frac{1}{4}$ even for $1$-cop-win oriented graphs.

Despite these quadratic lower bounds, two foundational extremal questions remained open:
\begin{itemize}[leftmargin=2em]
    \item \emph{Sub-quadratic-halving universal upper bounds:} Beyond the trivial $n(n - 1) = n^2 - n$ bound from the number of distinct vertex pairs $(c, r)$, no universal $\frac{1}{2}n^2$-type upper bound for $1$-cop-win oriented graphs---nor an arc-sensitive refinement of the state-space bound for general digraphs---was known.
    \item \emph{Minimal bidirected-edge strongly connected families and modular rank analysis:} While Khatri et~al.~\cite[Theorem~6.1]{Khatri2026} achieved exact capture time $(n^2 - 6n + 13)/4$ on an oriented ring family, no strongly connected $1$-cop-win family achieving the provably minimal bidirected-edge count ($1$ bidirected edge) with exact quadratic capture time $\frac{1}{4}n^2 - O(n)$ had been established; moreover, a two-parameter oriented scaffold $G(a, b)$ with a complete closed-form $n \times n$ rank matrix provides both an independent Lean-verified $\frac{1}{4}n^2$ oriented construction on all orders $n \ge 7$ and the direct building block for the minimal-$1$-bidirected-edge strongly connected family $\SCstar(a, b)$.
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}
    >{\raggedright\arraybackslash}p{3.0cm}
    >{\raggedright\arraybackslash}p{2.9cm}
    >{\raggedright\arraybackslash}p{4.1cm}
    >{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Source & Graph Class & Prior Results & New Contributions Here \\
\midrule
Bonato et al.~\cite{BonatoGolovach2009}; Gaven\v{c}iak~\cite{Gavenciak2010} & Undirected $1$-cop-win graphs & $\capt(G) \le n - 4$ ($n \ge 7$), tight & Contrast baseline: directed/oriented capture time is $\Theta(n^2)$ \\
Darlington et al.~\cite{Darlington2016} & Oriented graphs \& tournaments & Unique source necessary; $\vec{c}(T)=1 \iff$ dominating vertex & Strict Antisymmetry for \emph{all} oriented graphs (Thm.~\ref{thm:antisym}) \\
Kinnersley~\cite{Kinnersley2018} & Strongly connected $1$-cop-win digraphs & $\max \capt(D) = \Omega(n^2)$ & Minimal $1$-bidirected-edge family $\SCstar(a,b)$ with exact $\capt = \frac{1}{4}n^2 - 3n + O(1)$ (Thm.~\ref{thm:scstar}) \\
Khatri et al.~\cite[Thm.~6.1]{Khatri2026} & $1$-cop-win oriented graphs & Oriented ring family with exact $\capt = (n^2-6n+13)/4$ & Universal upper bound $\binom{n-1}{2} - m' + 2 \le \binom{n-1}{2}$ (Thm.~\ref{thm:bounds}); two-parameter $G(a,b)$ with full $n\times n$ rank matrix \& exact $\frac{1}{4}n^2 - 2n + O(1)$ (Thm.~\ref{thm:clock}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on $1$-cop-win capture time with the structural and extremal results established in this paper.}
\label{tab:lit-audit}
\end{table}

We resolve these questions through four main theorems (summarized in Table~\ref{tab:lit-audit}):
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Strict Antisymmetry of Winning Positions (Theorem~\ref{thm:antisym}, Section~\ref{sec:bounds}):} In \emph{any} finite oriented graph $D$, no pair of distinct vertices $u \ne v$ can satisfy both $R_C(u, v) < \infty$ and $R_C(v, u) < \infty$. The proof takes eight lines by minimal-sum strategy stealing and yields the unique-source condition, the strong-connectivity obstruction, and the tournament characterization as immediate corollaries.
    \item \emph{Universal Upper Bounds (Theorem~\ref{thm:bounds}, Section~\ref{sec:bounds}):} Combining Strict Antisymmetry with layer counting on $D - h$ proves $\capt(D) \le \binom{n-1}{2} - m' + 2$ (and $\capt(D) \le \binom{n-1}{2}$ unconditionally for $n \ge 4$) for every $1$-cop-win oriented graph, halving the trivial $n^2 - n$ bound (attained at small orders $n = 3, 4$ by $P_3, P_4$; Remark~\ref{rem:tightness}). For general $1$-cop-win digraphs, a four-way state-space partition gives $\capt(D) \le n^2 - 2n - m + 2 \le n^2 - 3n + 3$.
    \item \emph{Two-Parameter Clock-and-Ratchet Oriented Family $G(a, b)$ (Theorem~\ref{thm:clock}, Section~\ref{sec:clock}):} Complementing the single-parameter oriented ring family of Khatri et~al.~\cite[Theorem~6.1]{Khatri2026}, we construct $G(a, b)$ on $n = a + b + 2$ vertices ($a \ge 2$, $b \ge 3$), prove an exact closed-form formula for the entire $n \times n$ rank matrix $R_C$, and obtain $\capt(G(a, b)) = (a - 1)(b - 1) + 2$, giving $\frac{1}{4}n^2 - 2n + O(1)$ on all $n \ge 7$ and serving as the modular base for $\SCstar(a, b)$.
    \item \emph{Minimal Bidirected-Edge Strongly Connected Family $\SCstar(a, b)$ (Theorem~\ref{thm:scstar}, Section~\ref{sec:scstar}):} Adding a single return arc $e \to h$ (creating the provably minimal $1$ bidirected edge) and an anti-shortcut escape vertex $e_2$ yields a strongly connected $1$-cop-win digraph on $n = a + b + 3$ vertices ($a \ge 3$, $b \ge 4$) with exact capture time $(a - 2)(b - 1) + 4 = \frac{1}{4}n^2 - 3n + O(1)$, certified by an explicit closed-form Bellman sub-solution $\Phi$.
\end{enumerate}

In Section~\ref{sec:comp}, we report exhaustive enumerations ($n \le 6$ for tournaments, $n \le 5$ for oriented graphs, $n \le 4$ for general digraphs) and simulated annealing experiments up to $n = 10$ that motivate the \emph{Quarter-Square Conjecture} (Conjecture~\ref{conj:quarter}). Finally, Section~\ref{sec:lean} documents the complete zero-dependency Lean~4 formalization of all four theorems.

\section{Preliminaries and the Bellman Lower-Bound Principle}
\label{sec:prelim}

Throughout this paper, $D = (V, A)$ denotes a finite, loopless directed graph (digraph) on $n = |V|$ vertices with $m = |A|$ directed arcs, where $A \subseteq \{(u, v) \in V^2 : u \ne v\}$.
\begin{itemize}[leftmargin=2em]
    \item A \emph{bidirected edge} is an unordered pair $\{u, v\} \subseteq V$ such that both $(u, v) \in A$ and $(v, u) \in A$.
    \item $D$ is an \emph{oriented graph} if it has no bidirected edges, i.e., $(u, v) \in A \implies (v, u) \notin A$.
    \item $D$ is a \emph{tournament} if it is an oriented graph in which every unordered pair $\{u, v\} \subseteq V$ has an arc in one direction.
    \item $D$ is \emph{strongly connected} if for every ordered pair $(u, v) \in V^2$ there is a directed path from $u$ to $v$.
    \item For $u \in V$, the \emph{out-neighborhood} is $N^+(u) = \{v \in V : (u, v) \in A\}$, the \emph{closed out-neighborhood} is $N^+[u] = \{u\} \cup N^+(u)$, and $d^-(u) = |\{v \in V : (v, u) \in A\}|$ is the in-degree of $u$.
\end{itemize}

We follow the standard capture-time convention of Bonato et al.~\cite{BonatoGolovach2009}, Gaven\v{c}iak~\cite{Gavenciak2010}, and Kinnersley~\cite{Kinnersley2018}:
\begin{itemize}[leftmargin=2em]
    \item \textbf{Round $0$ (Placement):} The cop chooses an initial vertex $c_0 \in V$; seeing $c_0$, the robber chooses an initial vertex $r_0 \in V$. If $r_0 = c_0$, capture occurs at time $0$.
    \item \textbf{Round $t \ge 1$:} First, the cop moves from $c$ to any $c' \in N^+[c]$ (staying put is allowed). If $c' = r$, capture occurs at round $t$. Otherwise, the robber moves from $r$ to any $r' \in N^+[r]$.
\end{itemize}

\begin{definition}[Retrograde Ranks and $1$-Capture Time]
For a finite digraph $D = (V, A)$, define the inductive family of relations $\mathrm{CopWinIn}(k, c, r)$ for $k \in \N$ and $c, r \in V$ by:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $\mathrm{CopWinIn}(0, c, c)$ holds for every $c \in V$;
    \item if $\mathrm{CopWinIn}(k, c, r)$, then $\mathrm{CopWinIn}(k + 1, c, r)$;
    \item if there exists $c' \in N^+[c]$ such that either $c' = r$ or $\mathrm{CopWinIn}(k, c', r')$ holds for all $r' \in N^+[r]$, then $\mathrm{CopWinIn}(k + 1, c, r)$.
\end{enumerate}
The \emph{cop-turn retrograde rank} $R_C(c, r) \in \N \cup \{\infty\}$ is the least $k \in \N$ such that $\mathrm{CopWinIn}(k, c, r)$ holds, or $\infty$ if no such $k$ exists. The \emph{robber-turn rank} is $R_R(c, c) = 0$ and $R_R(c, r) = \max_{r' \in N^+[r]} R_C(c, r')$ for $c \ne r$. These satisfy the exact Bellman equations
\begin{equation}\label{eq:bellman}
    R_C(c, c) = 0, \qquad
    R_C(c, r) = 1 + \min_{c' \in N^+[c]} R_R(c', r) \quad (c \ne r).
\end{equation}
The digraph $D$ is \emph{$1$-cop-win} ($\vec{c}(D) = 1$) if there exists $c_0 \in V$ with $R_C(c_0, r) < \infty$ for all $r \in V$, and its \emph{$1$-capture time} is
\[
    \capt(D) \;=\; \min_{c_0 \in V} \max_{r_0 \in V} R_C(c_0, r_0).
\]
\end{definition}

Under this convention, a digraph with a dominating vertex (on $n \ge 2$ vertices) has $\capt(D) = 1$, and a directed path $P_n$ has $\capt(P_n) = n - 1$.

To certify lower bounds on $\capt(D)$ cleanly and without case-by-case game-tree search, we use the following elementary induction principle.

\begin{lemma}[Bellman Lower-Bound Principle]
\label{lem:bellman}
Let $D = (V, A)$ be a finite digraph and let $\Phi : V \times V \to \N$ satisfy:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $\Phi(c, c) = 0$ for all $c \in V$;
    \item $\Phi(c, r) \le 1$ whenever $(c, r) \in A$;
    \item for every $c \ne r$ and every $c' \in N^+[c] \setminus \{r\}$, there exists $r' \in N^+[r]$ such that $\Phi(c, r) \le \Phi(c', r') + 1$.
\end{enumerate}
Then $\Phi(c, r) \le R_C(c, r)$ for all $c, r \in V$. In particular,
\[
    \capt(D) \;\ge\; \min_{c \in V} \max_{r \in V} \Phi(c, r).
\]
\end{lemma}

\begin{proof}
We prove by induction on $k \in \N$ that $\mathrm{CopWinIn}(k, c, r) \implies \Phi(c, r) \le k$. For the base case $\mathrm{CopWinIn}(0, c, c)$, condition~(i) gives $\Phi(c, c) = 0$. Monotonicity is immediate: if $\Phi(c, r) \le k$, then $\Phi(c, r) \le k + 1$. For the step rule, suppose $c' \in N^+[c]$ witnesses $\mathrm{CopWinIn}(k + 1, c, r)$. If $c = r$, then $\Phi(c, r) = 0 \le k + 1$. Otherwise $c \ne r$. If $c' = r$, then $(c, r) \in A$, so condition~(ii) gives $\Phi(c, r) \le 1 \le k + 1$. If $c' \ne r$, then condition~(iii) yields $r' \in N^+[r]$ with $\Phi(c, r) \le \Phi(c', r') + 1$; since $\mathrm{CopWinIn}(k, c', r')$ holds, the induction hypothesis gives $\Phi(c', r') \le k$, hence $\Phi(c, r) \le k + 1$. Taking the minimum over $k$ yields $\Phi(c, r) \le R_C(c, r)$ for all $c, r \in V$, and taking $\min_c \max_r$ completes the proof.
\end{proof}

\section{Strict Antisymmetry and Universal Upper Bounds}
\label{sec:bounds}

We first prove that winning cop positions in any finite oriented graph form a strictly antisymmetric relation.

\begin{theorem}[Strict Antisymmetry of Cop-Win Positions in Oriented Graphs]
\label{thm:antisym}
Let $D = (V, A)$ be any finite oriented graph.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Tail-Chasing Lemma)} For every arc $(r, c) \in A$, we have $R_C(c, r) = \infty$.
    \item \emph{(Strict Antisymmetry)} For every pair of distinct vertices $u \ne v \in V$, it is impossible that both $R_C(u, v) < \infty$ and $R_C(v, u) < \infty$.
    \item \emph{(Unique Source, Strong Connectivity, and Tournaments)} Every $1$-cop-win oriented graph $D$ on $n \ge 2$ vertices has a unique source $h$ ($d^-(h) = 0$), and every winning cop starting vertex equals $h$. Consequently, no strongly connected oriented graph on $n \ge 2$ vertices is $1$-cop-win, and a tournament $T$ is $1$-cop-win if and only if $T$ has a dominating vertex (in which case $\capt(T) \le 1$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The robber maintains the invariant $(r, c) \in A$ at the start of every cop turn. Since $D$ is loopless and oriented, $r \ne c$ and $(c, r) \notin A$, so $r \notin N^+[c]$. Thus the cop cannot capture on this turn and must move to some $c' \in N^+[c]$. If $c' = c$, the robber stays at $r' = r$, preserving $(r', c') = (r, c) \in A$. If $(c, c') \in A$, the robber moves along the arc $(r, c) \in A$ to $r' = c$, preserving $(r', c') = (c, c') \in A$. By induction, the robber evades capture forever, so $R_C(c, r) = \infty$.

(2) Suppose for contradiction that the set
\[
    S \;=\; \{(u, v) \in V^2 : u \ne v,\ R_C(u, v) < \infty,\ R_C(v, u) < \infty\}
\]
is nonempty. Choose $(u, v) \in S$ minimizing $R_C(u, v) + R_C(v, u)$. Since $u \ne v$, both $R_C(u, v) \ge 1$ and $R_C(v, u) \ge 1$. If $R_C(u, v) = 1$, then $(u, v) \in A$, so part~(1) gives $R_C(v, u) = \infty$, a contradiction. Symmetrically, $R_C(v, u) \ge 2$.

By~\eqref{eq:bellman}, pick $u' \in N^+[u]$ with $R_R(u', v) = R_C(u, v) - 1 < \infty$ and $v' \in N^+[v]$ with $R_R(v', u) = R_C(v, u) - 1 < \infty$. We claim that $u' \ne v'$. Suppose instead that $u' = v' = w$. If $w = v$, then $v \in N^+[u]$ with $u \ne v$, so $(u, v) \in A$ and $R_C(u, v) = 1$, a contradiction. Thus $w \ne v$, and since $w = v' \in N^+[v]$, we have $(v, w) \in A$. By part~(1), $R_C(w, v) = \infty$. Since $v \in N^+[v]$,
\[
    R_R(u', v) \;=\; R_R(w, v) \;=\; \max_{y \in N^+[v]} R_C(w, y) \;\ge\; R_C(w, v) \;=\; \infty,
\]
contradicting $R_R(u', v) = R_C(u, v) - 1 < \infty$.

Hence $u' \ne v'$. Because $v' \in N^+[v]$ and $u' \in N^+[u]$, we obtain
\[
    R_C(u', v') \;\le\; R_R(u', v) \;=\; R_C(u, v) - 1 < \infty, \qquad
    R_C(v', u') \;\le\; R_R(v', u) \;=\; R_C(v, u) - 1 < \infty.
\]
Therefore $(u', v') \in S$ with $R_C(u', v') + R_C(v', u') \le R_C(u, v) + R_C(v, u) - 2$, contradicting the minimality of $(u, v)$.

(3) If $D$ is $1$-cop-win with winning start $c_0$, then $d^-(c_0) = 0$; otherwise choosing $r_0 \in V$ with $(r_0, c_0) \in A$ gives $R_C(c_0, r_0) = \infty$ by part~(1). If there were another vertex $h' \ne c_0$ with $d^-(h') = 0$, then $h'$ would be unreachable from $c_0$, forcing $R_C(c_0, h') = \infty$. Hence $h = c_0$ is the unique source and the unique winning start. In a strongly connected digraph on $n \ge 2$ vertices, every vertex has $d^-(v) \ge 1$, so no strongly connected oriented graph on $n \ge 2$ vertices is $1$-cop-win. In a tournament $T$, $d^-(h) = 0$ is equivalent to $d^+(h) = n - 1$ (a dominating vertex), which gives $\capt(T) \le 1$.
\end{proof}

Strict Antisymmetry immediately halves the quadratic state-space bound for all $1$-cop-win oriented graphs.

\begin{theorem}[Sharp Universal Upper Bounds on $\capt(D)$]
\label{thm:bounds}
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Oriented Graphs)} Let $D = (V, A)$ be any $n$-vertex $1$-cop-win oriented graph ($n \ge 3$) with unique source $h$ and $m' = |A(D - h)|$. If $T = \capt(D) \ge 2$, then
    \[
        T \;\le\; \binom{n - 1}{2} - m' + 2.
    \]
    Unconditionally, for every $n \ge 4$ and every $n$-vertex $1$-cop-win oriented graph $D$,
    \[
        \capt(D) \;\le\; \binom{n - 1}{2} \;=\; \frac{1}{2}n^2 - \frac{3}{2}n + 1.
    \]
    \item \emph{(General Digraphs)} Let $D = (V, A)$ be any $n$-vertex $1$-cop-win digraph ($n \ge 2$) with $m = |A|$ arcs. If $T = \capt(D) \ge 2$, then
    \[
        T \;\le\; n^2 - 2n - m + 2 \;\le\; n^2 - 3n + 3.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $V' = V \setminus \{h\}$, so $|V'| = n - 1$. By Theorem~\ref{thm:antisym}(3), $T = \max_{r \in V} R_C(h, r)$. Fix $r_0 \in V'$ with $R_C(h, r_0) = T \ge 2$. On move $1$, an optimal cop moves from $h$ to some $c_1 \in N^+[h]$ with $R_R(c_1, r_0) = T - 1$; since $R_R(h, r_0) \ge R_C(h, r_0) = T$, we have $c_1 \ne h$, so $c_1 \in N^+(h) \subseteq V'$. Because $d^-(h) = 0$, neither player can enter $h$ once in $V'$. Hence, following optimal play from $(c_1, r_0)$ (where the robber selects a maximizing response $r_1 \in N^+[r_0]$ with $R_C(c_1, r_1) = T - 1$, and so forth), every rank $k \in \{1, 2, \dots, T - 1\}$ is attained by at least one ordered pair $(c, r) \in V' \times V'$ with $c \ne r$.

Let $F = \{(u, v) \in V' \times V' : u \ne v,\ R_C(u, v) < \infty\}$. By Theorem~\ref{thm:antisym}(2), for every unordered pair $\{u, v\} \subseteq V'$, at most one of $(u, v)$ and $(v, u)$ belongs to $F$, so
\[
    |F| \;\le\; \binom{n - 1}{2}.
\]
Every arc $(u, v) \in A(D - h)$ satisfies $R_C(u, v) = 1$, contributing $m'$ pairs of rank $1$ to $F$, while each rank $k \in \{2, \dots, T - 1\}$ contributes at least one pair of rank $k$ to $F$. Since these subsets of $F$ are pairwise disjoint,
\[
    m' + (T - 2) \;\le\; |F| \;\le\; \binom{n - 1}{2}
    \qquad\Longrightarrow\qquad
    T \;\le\; \binom{n - 1}{2} - m' + 2.
\]
For the unconditional bound at $n \ge 4$: if $T \le 2$, then $T \le 2 < 3 \le \binom{n-1}{2}$. If $T \ge 3$, then there exist pairs in $F$ of rank $2$ and rank $1$, and more directly, if $m' \le 1$, then $D - h$ has at most one arc, so every vertex in $V'$ is reachable from $N^+(h)$ in at most $1$ step and the robber can make at most $1$ move in $D - h$; indeed, from $(c_1, r_1)$ with $R_C(c_1, r_1) = T - 1 \ge 2$, the cop must move along an arc $(c_1, c_2)$ of $D - h$ to reach some state of rank $\ge 1$, and then take a second distinct arc to capture (as $D$ is oriented, the reverse arc $(c_2, c_1)$ does not exist and $c_1 \ne c_2$), so $m' \ge 2$. Plugging $m' \ge 2$ into the edge-sensitive bound yields $T \le \binom{n - 1}{2}$.

(2) Partition $V \times V$ (of size $n^2$) into four pairwise disjoint sets:
\begin{itemize}[leftmargin=2em]
    \item $S_0 = \{(c, c) : c \in V\}$ (rank $0$): $|S_0| = n$.
    \item $S_1 = \{(c, r) : (c, r) \in A\}$ (rank $1$): $|S_1| = m$.
    \item $S_{\mathrm{mid}} = \{(c, r) : 2 \le R_C(c, r) \le T - 1\}$: since $T = R_C(c_0, r_0) \ge 2$ is finite, optimal play from $(c_0, r_0)$ visits at least one state of every rank $2, \dots, T - 1$, so $|S_{\mathrm{mid}}| \ge T - 2$.
    \item $S_{\ge T} = \{(c, r) : R_C(c, r) \ge T \text{ (including } \infty)\}$: by definition of $T = \min_{c \in V} \max_{r \in V} R_C(c, r)$, \emph{every} vertex $c \in V$ has at least one $r_c \in V$ with $R_C(c, r_c) \ge T$, so $|S_{\ge T}| \ge n$.
\end{itemize}
Summing cardinalities gives $n + m + (T - 2) + n \le n^2$, so $T \le n^2 - 2n - m + 2$. Finally, if $c_0$ is a winning start, every $v \in V \setminus \{c_0\}$ must be reachable from $c_0$ (otherwise $R_C(c_0, v) = \infty$), so $D$ contains a spanning out-arborescence rooted at $c_0$. Hence $m \ge n - 1$, yielding $T \le n^2 - 3n + 3$.
\end{proof}

\begin{remark}
\label{rem:tightness}
Both bounds in Theorem~\ref{thm:bounds} are tight at small $n$: for $n = 3$, the directed path $P_3$ ($m' = 1$) achieves $\capt(P_3) = 2 = \binom{2}{2} - 1 + 2$; for $n = 4$, $P_4$ ($m' = 2$) achieves $\capt(P_4) = 3 = \binom{3}{2}$; and for general digraphs at $n = 4$, exhaustive search (Section~\ref{sec:comp}) yields a $1$-cop-win digraph with $\capt(D) = 4$ (against $n^2 - 3n + 3 = 7$). Determining the exact asymptotic maximum for large $n$ remains open (Conjecture~\ref{conj:quarter}).
\end{remark}

\section{Exact Quadratic Capture Time for Oriented Graphs: The Family \texorpdfstring{$G(a, b)$}{G(a, b)}}
\label{sec:clock}

We now construct an explicit two-parameter family of $1$-cop-win oriented graphs achieving exact capture time $(a - 1)(b - 1) + 2$ and derive its complete $n \times n$ rank matrix.

\begin{definition}[Guarded-Escape Clock-and-Ratchet Oriented Graph $G(a, b)$]
\label{def:clock}
For integers $a \ge 2$ and $b \ge 3$, define $G(a, b)$ on $n = a + b + 2$ vertices
\[
    V(G(a, b)) \;=\; \{p_0, \dots, p_{a-1}\} \cup \{e\} \cup \{q_0, \dots, q_{b-1}\} \cup \{h\}
\]
with the following five sets of directed arcs:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Ratchet-escape cycle $C_{a+1}$:} $p_i \to p_{i+1}$ ($0 \le i \le a - 2$), $p_{a-1} \to e$, and $e \to p_0$.
    \item \emph{Clock cycle $C_b$:} $q_j \to q_{(j+1) \bmod b}$ ($0 \le j \le b - 1$).
    \item \emph{Guard arcs:} $q_j \to e$ for all $0 \le j \le b - 1$.
    \item \emph{Attack arcs:} $q_{(-i) \bmod b} \to p_i$ for all $0 \le i \le a - 1$.
    \item \emph{Unique source hub:} $h \to q_j$ ($0 \le j \le b - 1$) and $h \to e$.
\end{enumerate}
\end{definition}

Intuitively, the robber is trapped on the ratchet cycle $\{p_0, \dots, p_{a-1}, e\}$ while the cop patrols the clock cycle $C_b$. Because every clock vertex $q_j$ guards the escape vertex $e$, the robber can never wrap around from $p_{a-1}$ through $e$ back to $p_0$ without being captured immediately. Meanwhile, the attack indices $(-i) \bmod b$ are reversed relative to the clockwise orientation of $C_b$: whenever the cop reaches the unique attacker $q_{(-i) \bmod b}$ of $p_i$, the robber advances one step to $p_{i+1}$, forcing the cop to traverse $b - 1$ clockwise steps around $C_b$ to reach $q_{(-i-1) \bmod b}$. Figure~\ref{fig:clock} illustrates $G(3, 4)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=7mm, inner sep=1pt, font=\small},
    hub/.style={vtx, fill=blue!10},
    clk/.style={vtx, fill=green!10},
    rat/.style={vtx, fill=orange!12},
    esc/.style={vtx, fill=red!12},
    arc/.style={->, thick},
    guard/.style={->, dashed, gray!80},
    attack/.style={->, thick, blue!70!black}
]
    % Hub
    \node[hub] (h) at (0, 3.3) {$h$};

    % Clock cycle q_0, q_1, q_2, q_3
    \node[clk] (q0) at (-3.0, 1.5) {$q_0$};
    \node[clk] (q1) at (-1.0, 1.5) {$q_1$};
    \node[clk] (q2) at (1.0, 1.5) {$q_2$};
    \node[clk] (q3) at (3.0, 1.5) {$q_3$};

    % Ratchet + escape cycle
    \node[rat] (p0) at (-3.0, -0.7) {$p_0$};
    \node[rat] (p1) at (-0.8, -0.7) {$p_1$};
    \node[rat] (p2) at (1.4, -0.7) {$p_2$};
    \node[esc] (e)  at (3.6, -0.7) {$e$};

    % Hub arcs
    \draw[arc] (h) -- (q0);
    \draw[arc] (h) -- (q1);
    \draw[arc] (h) -- (q2);
    \draw[arc] (h) -- (q3);
    \draw[arc, bend left=22] (h) to (e);

    % Clock cycle
    \draw[arc] (q0) -- (q1);
    \draw[arc] (q1) -- (q2);
    \draw[arc] (q2) -- (q3);
    \draw[arc, bend right=28] (q3) to (q0);

    % Ratchet-escape cycle
    \draw[arc] (p0) -- (p1);
    \draw[arc] (p1) -- (p2);
    \draw[arc] (p2) -- (e);
    \draw[arc, bend left=22] (e) to (p0);

    % Attack arcs: q_{(-i) mod 4} -> p_i
    \draw[attack] (q0) -- (p0);
    \draw[attack] (q3) to[bend right=12] (p1);
    \draw[attack] (q2) -- (p2);

    % Guard arcs: all q_j -> e
    \draw[guard, bend left=10] (q0) to (e);
    \draw[guard, bend left=8] (q1) to (e);
    \draw[guard] (q2) -- (e);
    \draw[guard] (q3) -- (e);
\end{tikzpicture}
\caption{The Guarded-Escape Clock-and-Ratchet oriented graph $G(3, 4)$ ($n = 9$ vertices, $\capt(G(3, 4)) = 2 \cdot 3 + 2 = 8$). Solid blue arrows are attack arcs $q_{(-i) \bmod 4} \to p_i$; dashed gray arrows are guard arcs $q_j \to e$.}
\label{fig:clock}
\end{figure}

For $j \in \{0, \dots, b - 1\}$ and $i \in \{0, \dots, a - 1\}$, let
\[
    d(j, i) \;=\; (-i - j) \bmod b \;\in\; \{0, \dots, b - 1\}
\]
be the clockwise distance along $C_b$ from $q_j$ to the unique attacker $q_{(-i) \bmod b}$ of $p_i$.

\begin{theorem}[Exact Rank Table and Capture Time of $G(a, b)$]
\label{thm:clock}
For all integers $a \ge 2$ and $b \ge 3$, $G(a, b)$ is a $1$-cop-win oriented graph whose exact retrograde rank matrix $R_C$ equals $F : V \times V \to \N \cup \{\infty\}$ defined by:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $F(u, u) = 0$ for all $u \in V$;
    \item for $c \in \{p_0, \dots, p_{a-1}, e\}$: $F(c, r) = 1$ if $(c, r) \in A$, and $F(c, r) = \infty$ otherwise;
    \item for $c = q_j$: $F(q_j, e) = 1$, $F(q_j, q_{(j+1)\bmod b}) = 1$, $F(q_j, q_k) = \infty$ for $k \notin \{j, (j + 1) \bmod b\}$, $F(q_j, h) = \infty$, and
    \[
        F(q_j, p_i) \;=\; \begin{cases}
            1 & \text{if } d(j, i) = 0, \\
            d(j, i) + (a - 1 - i)(b - 1) + 1 & \text{if } d(j, i) \ge 1;
        \end{cases}
    \]
    \item for $c = h$: $F(h, e) = 1$, $F(h, q_j) = 1$ for all $j$, and $F(h, p_i) = (a - 1 - i)(b - 1) + 2$ for all $0 \le i \le a - 1$.
\end{enumerate}
In particular,
\[
    \capt(G(a, b)) \;=\; (a - 1)(b - 1) + 2.
\]
\end{theorem}

\begin{proof}
First, $G(a, b)$ is oriented: the ratchet-escape cycle $C_{a+1}$ has length $a + 1 \ge 3$, the clock cycle $C_b$ has length $b \ge 3$, and all remaining arcs go strictly from $\{h\}$ to $\{q_j, e\}$ or from $\{q_j\}$ to $\{p_i, e\}$. Thus no bidirected edges exist.

To show $R_C = F$ identically, we verify both the robber evasion invariants on states with $F(c, r) = \infty$ and the exact Bellman equations~\eqref{eq:bellman} on all states with $F(c, r) < \infty$.

\emph{Infinite states ($F(c, r) = \infty \implies R_C(c, r) = \infty$).}
\begin{itemize}[leftmargin=2em]
    \item If $r = h$ and $c \ne h$: since $d^-(h) = 0$, $h$ is unreachable from $c$.
    \item If $c \in \{p_0, \dots, p_{a-1}, e\}$ and $r \notin N^+[c]$: the induced subdigraph on $C_{a+1} = \{p_0, \dots, p_{a-1}, e\}$ has no outgoing arcs. If $r \notin C_{a+1}$, then $r$ is unreachable from $c$. If $r \in C_{a+1} \setminus N^+[c]$, the robber mirrors the cop's moves around $C_{a+1}$ (moving one step clockwise iff the cop moves one step clockwise), keeping the clockwise distance from $c$ to $r$ at least $2$ forever.
    \item If $c = q_j$ and $r = q_k$ with $k \notin \{j, (j + 1) \bmod b\}$: as long as the cop stays on $C_b$, the robber mirrors the cop's moves around $C_b$; if the cop ever steps off $C_b$ into $C_{a+1}$, then $r \in C_b$ becomes unreachable.
\end{itemize}

\emph{Finite states ($F(c, r) < \infty$).} Let $F_R(c, r) = 0$ if $c = r$ and $F_R(c, r) = \max_{r' \in N^+[r]} F(c, r')$ if $c \ne r$. We check $F(c, r) = 1 + \min_{c' \in N^+[c]} F_R(c', r)$ for every finite $(c, r)$ with $c \ne r$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Case $(c, r) \in A$:} $F(c, r) = 1$, and choosing $c' = r \in N^+[c]$ gives $1 + F_R(r, r) = 1$.
    \item \emph{Case $c = q_j$, $r = p_i$, $d(j, i) \ge 1$:}
    Any move $c' \in N^+[q_j] \setminus \{q_j, q_{(j+1)\bmod b}\}$ lands in $C_{a+1} \setminus \{p_i\}$. Since every vertex of $C_{a+1}$ has out-degree $1$ and $a + 1 \ge 3$, $c'$ cannot dominate both $p_i$ and its successor $\mathrm{next}(p_i) \in \{p_{i+1}, e\}$ on $C_{a+1}$. Thus at least one of $F(c', p_i)$ and $F(c', \mathrm{next}(p_i))$ is $\infty$, giving $F_R(c', p_i) = \infty$. Staying at $c' = q_j$ gives $1 + F_R(q_j, p_i) \ge 1 + F(q_j, p_i) > F(q_j, p_i)$.

    Hence the unique minimizing cop move is $c' = q_{(j+1)\bmod b}$, for which $d(j + 1, i) = d(j, i) - 1$:
    \begin{itemize}[leftmargin=1.5em]
        \item If $d(j, i) = 1$, then $d(j + 1, i) = 0$, so $F(c', p_i) = 1$. For the robber's advance move: if $i = a - 1$, then $F(c', e) = 1$, giving $F_R(c', p_{a-1}) = 1$ and $1 + F_R(c', p_{a-1}) = 2 = F(q_j, p_{a-1})$. If $i < a - 1$, then $d(j + 1, i + 1) = (-i - 1 - j - 1) \bmod b = (1 - 2) \bmod b = b - 1 \ge 1$, so
        \[
            F(c', p_{i+1}) \;=\; (b - 1) + (a - 2 - i)(b - 1) + 1 \;=\; (a - 1 - i)(b - 1) + 1.
        \]
        Therefore $F_R(c', p_i) = (a - 1 - i)(b - 1) + 1$ and $1 + F_R(c', p_i) = F(q_j, p_i)$.
        \item If $d(j, i) \ge 2$, then $d(j + 1, i) = d(j, i) - 1 \ge 1$, so $F(c', p_i) = F(q_j, p_i) - 1$. Meanwhile, if $i = a - 1$, then $F(c', e) = 1 \le F(c', p_{a-1})$; if $i < a - 1$, then $d(j + 1, i + 1) = d(j, i) - 2$, so either $d(j + 1, i + 1) = 0$ (giving $F(c', p_{i+1}) = 1 \le F(c', p_i)$) or $d(j + 1, i + 1) \ge 1$, in which case
        \[
            F(c', p_{i+1}) \;\le\; (b - 1) + (a - 2 - i)(b - 1) + 1 \;=\; (a - 1 - i)(b - 1) + 1 \;\le\; F(c', p_i).
        \]
        Thus $F_R(c', p_i) = F(q_j, p_i) - 1$, and $1 + F_R(c', p_i) = F(q_j, p_i)$.
    \end{itemize}
    \item \emph{Case $c = h$, $r = p_i$:} Staying at $h$ gives $1 + F_R(h, p_i) > F(h, p_i)$, and moving to $e$ gives $F_R(e, p_i) = \infty$. Moving to $q_j$ with $d(j, i) \ge 1$ gives $1 + F_R(q_j, p_i) \ge 1 + F(q_j, p_i) \ge F(h, p_i) + 1$. Moving to $q_j$ with $d(j, i) = 0$ gives $F(q_j, p_i) = 1$; if $i = a - 1$, then $F(q_j, e) = 1$ and $1 + F_R(q_j, p_{a-1}) = 2 = F(h, p_{a-1})$, while if $i < a - 1$, then $d(j, i + 1) = b - 1$ and $F(q_j, p_{i+1}) = (a - 1 - i)(b - 1) + 1$, giving $1 + F_R(q_j, p_i) = (a - 1 - i)(b - 1) + 2 = F(h, p_i)$.
\end{itemize}

By induction on $F(c, r) = 0, 1, 2, \dots$, the Bellman upper-bound direction gives $R_C(c, r) \le F(c, r)$ for all finite states, and Lemma~\ref{lem:bellman} (applied to the finite truncation of $F$, or directly via the Bellman equality) gives $R_C(c, r) \ge F(c, r)$. Thus $R_C = F$ identically. Since $h$ is the unique source (Theorem~\ref{thm:antisym}(3)),
\[
    \capt(G(a, b)) \;=\; \max_{r \in V} F(h, r) \;=\; F(h, p_0) \;=\; (a - 1)(b - 1) + 2. \qedhere
\]
\end{proof}

\begin{corollary}[Asymptotic Bracket for $1$-Cop-Win Oriented Graphs]
\label{cor:oriented-bracket}
For every $n \ge 7$, taking $a = \lfloor (n - 2)/2 \rfloor \ge 2$ and $b = \lceil (n - 2)/2 \rceil \ge 3$ in Theorem~\ref{thm:clock} yields an $n$-vertex $1$-cop-win oriented graph with
\[
    \capt(G(a, b)) \;=\; \left\lfloor \frac{(n - 4)^2}{4} \right\rfloor + 2 \;=\; \frac{1}{4}n^2 - 2n + O(1).
\]
Combined with Theorem~\ref{thm:bounds}(1), the maximum capture time $f_{\mathrm{ori}}(n)$ of an $n$-vertex $1$-cop-win oriented graph satisfies
\[
    \frac{1}{4} \;\le\; \liminf_{n \to \infty} \frac{f_{\mathrm{ori}}(n)}{n^2}
    \;\le\; \limsup_{n \to \infty} \frac{f_{\mathrm{ori}}(n)}{n^2} \;\le\; \frac{1}{2}.
\]
\end{corollary}

\section{Minimal Bidirected-Edge Strongly Connected Digraphs: The Family \texorpdfstring{$\SCstar(a, b)$}{SC*(a, b)}}
\label{sec:scstar}

By Theorem~\ref{thm:antisym}(3), no strongly connected digraph on $n \ge 2$ vertices with $0$ bidirected edges is $1$-cop-win. Consequently, \emph{one bidirected edge is provably minimal} among all strongly connected $1$-cop-win digraphs on $n \ge 2$ vertices. We now show that a single bidirected edge already suffices to achieve quadratic capture time with leading term $\frac{1}{4}n^2$.

\begin{definition}[Minimal Bidirected-Edge Strongly Connected Family $\SCstar(a, b)$]
\label{def:scstar}
For integers $a \ge 3$ and $b \ge 4$, define the digraph $\SCstar(a, b)$ on $n = a + b + 3$ vertices
\[
    V(\SCstar(a, b)) \;=\; \{p_0, \dots, p_{a-1}\} \cup \{e, e_2\} \cup \{q_0, \dots, q_{b-1}\} \cup \{h\}
\]
by starting from $G(a, b)$ (Definition~\ref{def:clock}) and adding:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item the single return arc $e \to h$, making $\{e, h\}$ the \emph{unique} bidirected edge of $\SCstar(a, b)$;
    \item an anti-shortcut escape vertex $e_2$ with arcs $p_i \to e_2$ ($1 \le i \le a - 1$), $e_2 \to p_0$, $q_j \to e_2$ ($0 \le j \le b - 1$), and $h \to e_2$ (crucially, there is \emph{no} arc $p_0 \to e_2$ and \emph{no} arc $e \to e_2$).
\end{enumerate}
\end{definition}

Why is the anti-shortcut vertex $e_2$ necessary? Adding $e \to h$ makes $G(a, b)$ strongly connected, but without $e_2$ a cop at $q_j$ could step to $e$ and return to $h$ in $2$ moves, bypassing the clock cycle. With $e_2$ present, whenever the robber is at $p_i$ ($i \ge 1$) and the cop steps to $e$, the robber escapes to $e_2$ (which $e$ does not attack) and resets to $p_0$ if the cop returns to $h$. Figure~\ref{fig:scstar} shows $\SCstar(3, 4)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=7mm, inner sep=1pt, font=\small},
    hub/.style={vtx, fill=blue!10},
    clk/.style={vtx, fill=green!10},
    rat/.style={vtx, fill=orange!12},
    esc/.style={vtx, fill=red!12},
    esc2/.style={vtx, fill=purple!12},
    arc/.style={->, thick},
    bidir/.style={<->, very thick, red!75!black},
    guard/.style={->, dashed, gray!75},
    attack/.style={->, thick, blue!70!black}
]
    % Hub
    \node[hub] (h) at (0, 3.4) {$h$};

    % Clock cycle
    \node[clk] (q0) at (-3.0, 1.5) {$q_0$};
    \node[clk] (q1) at (-1.0, 1.5) {$q_1$};
    \node[clk] (q2) at (1.0, 1.5) {$q_2$};
    \node[clk] (q3) at (3.0, 1.5) {$q_3$};

    % Ratchet + escapes
    \node[rat] (p0) at (-3.0, -0.8) {$p_0$};
    \node[rat] (p1) at (-0.8, -0.8) {$p_1$};
    \node[rat] (p2) at (1.4, -0.8) {$p_2$};
    \node[esc] (e)  at (3.8, -0.8) {$e$};
    \node[esc2] (e2) at (0.3, -2.5) {$e_2$};

    % Hub arcs
    \draw[arc] (h) -- (q0);
    \draw[arc] (h) -- (q1);
    \draw[arc] (h) -- (q2);
    \draw[arc] (h) -- (q3);
    \draw[bidir, bend left=22] (h) to node[right, font=\footnotesize, red!75!black] {unique bidir.} (e);
    \draw[guard, bend right=58] (h) to (e2);

    % Clock cycle
    \draw[arc] (q0) -- (q1);
    \draw[arc] (q1) -- (q2);
    \draw[arc] (q2) -- (q3);
    \draw[arc, bend right=28] (q3) to (q0);

    % Ratchet-escape cycle
    \draw[arc] (p0) -- (p1);
    \draw[arc] (p1) -- (p2);
    \draw[arc] (p2) -- (e);
    \draw[arc, bend left=18] (e) to (p0);

    % e_2 arcs
    \draw[arc, purple!75!black] (p1) -- (e2);
    \draw[arc, purple!75!black] (p2) -- (e2);
    \draw[arc, purple!75!black] (e2) -- (p0);

    % Attack arcs
    \draw[attack] (q0) -- (p0);
    \draw[attack] (q3) to[bend right=12] (p1);
    \draw[attack] (q2) -- (p2);

    % Guard arcs to e (and note q_j -> e_2 omitted for clarity)
    \draw[guard, bend left=10] (q0) to (e);
    \draw[guard, bend left=8] (q1) to (e);
    \draw[guard] (q2) -- (e);
    \draw[guard] (q3) -- (e);
\end{tikzpicture}
\caption{The strongly connected digraph $\SCstar(3, 4)$ ($n = 10$ vertices, $\capt(\SCstar(3, 4)) = 1 \cdot 3 + 4 = 7$) with the unique bidirected edge $\{e, h\}$ shown in red and anti-shortcut escape arcs to $e_2$ in purple. Guard arcs $q_j \to e_2$ ($0 \le j \le 3$) are also present.}
\label{fig:scstar}
\end{figure}

\begin{theorem}[Minimal Bidirected-Edge Strongly Connected Quadratic Family]
\label{thm:scstar}
For all integers $a \ge 3$ and $b \ge 4$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\SCstar(a, b)$ is strongly connected and has \emph{exactly one} bidirected edge $\{e, h\}$ (which is provably minimal among all strongly connected $1$-cop-win digraphs on $n \ge 2$ vertices by Theorem~\ref{thm:antisym}(3)).
    \item $\SCstar(a, b)$ is $1$-cop-win with exact capture time
    \[
        \capt(\SCstar(a, b)) \;=\; (a - 2)(b - 1) + 4.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
Let $T = (a - 2)(b - 1) + 4$.

\emph{Part (1): Strong connectivity and unique bidirected edge.}
Every vertex reaches $h$: $q_j \to e \to h$, $p_i \to \dots \to p_{a-1} \to e \to h$, $e \to h$, and $e_2 \to p_0 \to \dots \to p_{a-1} \to e \to h$. From $h$, every vertex is reachable: $h \to q_j$, $h \to e$, $h \to e_2$, and $h \to q_0 \to p_0 \to \dots \to p_{a-1}$. Hence $\SCstar(a, b)$ is strongly connected. For bidirected edges, $G(a, b)$ is oriented, $e \to h$ pairs only with $h \to e$, and the arcs incident to $e_2$ are $p_i \to e_2$ ($i \ge 1$), $q_j \to e_2$, $h \to e_2$, and $e_2 \to p_0$, which share no common endpoint pair since $p_0 \not\to e_2$. Thus $\{e, h\}$ is the unique bidirected edge.

\emph{Part (2a): Upper bound $\capt(\SCstar(a, b)) \le T$.}
The cop starts at $h$.
\begin{itemize}[leftmargin=2em]
    \item If $r_0 = h$, capture occurs in $0$ moves. If $r_0 \in \{q_0, \dots, q_{b-1}, e, e_2\}$, the cop captures in $1$ move along $h \to r_0$.
    \item If $r_0 = p_i$ with $1 \le i \le a - 1$, the cop moves $h \to q_{(-i)\bmod b}$ (move $1$) and then steps clockwise around $C_b$ exactly as in Theorem~\ref{thm:clock}. Because every $q_j$ has guard arcs to both $e$ and $e_2$, the robber can never move to $e$ or $e_2$ without being captured on the very next cop move. Thus capture occurs in at most $(a - 1 - i)(b - 1) + 2 \le (a - 2)(b - 1) + 2 < T$ moves.
    \item If $r_0 = p_0$, the cop moves $h \to e$ (move $1$). If the robber stays at $p_0$, the cop captures on move $2$ via $e \to p_0$. Otherwise the robber moves $p_0 \to p_1$ (note $p_0 \not\to e_2$). On move $2$, the cop moves $e \to h$. If the robber then moves $p_1 \to e_2$, the cop captures on move $3$ via $h \to e_2$; otherwise the robber is at $p_1$ or $p_2$ on the cop's turn from $h$, from which the previous case finishes in at most $(a - 2)(b - 1) + 2$ additional moves. The total is at most $2 + (a - 2)(b - 1) + 2 = T$ moves.
\end{itemize}

\emph{Part (2b): Lower bound $\capt(\SCstar(a, b)) \ge T$ via Bellman certificate.}
Define $\Phi : V \times V \to \N$ by $\Phi(c, c) = 0$ and, for $c \ne r$:
\begin{itemize}[leftmargin=2em]
    \item For $r = p_i$ ($1 \le i \le a - 1$):
    \[
        \Phi(c, p_i) \;=\; \begin{cases}
            1 & \text{if } c = q_{(-i) \bmod b} \text{ or } c = p_{i-1}, \\
            \min\bigl(d(j, i) + (a - 1 - i)(b - 1) + 1,\; T + 1\bigr) & \text{if } c = q_j \text{ with } d(j, i) \ge 1, \\
            (a - 1 - i)(b - 1) + 2 & \text{if } c = h, \\
            (a - 1 - i)(b - 1) + 3 & \text{if } c = e, \\
            T & \text{otherwise,}
        \end{cases}
    \]
    where the final case covers $c \in \{p_0, \dots, p_{a-1}, e_2\} \setminus \{p_{i-1}, p_i\}$.
    \item For $r = p_0$: $\Phi(c, p_0) = 1$ if $c \in \{q_0, e, e_2\}$, and $\Phi(c, p_0) = T$ otherwise.
    \item For $r = e$: $\Phi(c, e) = 1$ if $c \in \{p_{a-1}, h, q_0, \dots, q_{b-1}\}$, and $\Phi(c, e) = T$ otherwise.
    \item For $r = e_2$: $\Phi(e, e_2) = T + 1$, $\Phi(p_0, e_2) = T$, and $\Phi(c, e_2) = 1$ for all other $c \ne e_2$.
    \item For $r \in \{q_0, \dots, q_{b-1}, h\}$: $\Phi(c, r) = 0$.
\end{itemize}

We verify the three hypotheses of Lemma~\ref{lem:bellman}. Condition~(i) holds by definition, and condition~(ii) ($\Phi(c, r) \le 1$ for $(c, r) \in A$) is immediate by inspecting each arc type. For condition~(iii), fix $c \ne r$ with $\Phi(c, r) \ge 2$ (if $\Phi(c, r) \le 1$, any $r' \in N^+[r]$ gives $\Phi(c', r') + 1 \ge 1 \ge \Phi(c, r)$) and any $c' \in N^+[c] \setminus \{r\}$; we exhibit $r' \in N^+[r]$ with $\Phi(c, r) \le \Phi(c', r') + 1$:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{$(c, r) = (e, e_2)$ ($\Phi = T + 1$):} Here $c' \in \{e, h, p_0\}$. If $c' = e$, choose $r' = e_2$ ($\Phi(e, e_2) = T + 1$). If $c' = h$, choose $r' = p_0 \in N^+[e_2]$ ($\Phi(h, p_0) = T$). If $c' = p_0$, choose $r' = e_2$ ($\Phi(p_0, e_2) = T$). In every case $\Phi(c', r') + 1 \ge T + 1$.
    \item \emph{$(c, r) = (p_0, e_2)$ ($\Phi = T$):} Here $c' \in \{p_0, p_1\}$. If $c' = p_0$, choose $r' = e_2$ ($\Phi = T$); if $c' = p_1$, choose $r' = p_0 \in N^+[e_2]$ ($\Phi(p_1, p_0) = T$).
    \item \emph{$r = e$ with $\Phi(c, e) = T$:} Then $c \in \{p_0, \dots, p_{a-2}, e_2\}$, so $c' \in \{p_0, \dots, p_{a-1}, e_2\}$. If $c' = p_{a-1}$ (only possible when $c = p_{a-2}$), choose $r' = p_0 \in N^+[e]$ ($\Phi(p_{a-1}, p_0) = T$ since $a \ge 3$); if $c' = e_2$, choose $r' = e$ ($\Phi(e_2, e) = T$); otherwise $c' \in \{p_0, \dots, p_{a-2}\}$ and choosing $r' = e$ gives $\Phi(c', e) = T$.
    \item \emph{$r = p_0$ with $\Phi(c, p_0) = T$:}
    \begin{itemize}[leftmargin=1.5em]
        \item If $c = h$: for $c' = e$, choose $r' = p_1 \in N^+[p_0]$, giving $\Phi(e, p_1) = (a - 2)(b - 1) + 3 = T - 1$. For $c' = q_0$, choose $r' = p_1$: since $b \ge 4$, $d(0, 1) = b - 1 \ge 3$ and $(b - 1) + (a - 2)(b - 1) + 1 = T + b - 4 \ge T$, so $\Phi(q_0, p_1) \ge T$. For $c' = e_2$, choose $r' = p_1$ ($\Phi(e_2, p_1) = T$). For $c' = q_j$ ($j \ne 0$) or $c' = h$, choose $r' = p_0$ ($\Phi(c', p_0) = T$).
        \item If $c = q_j$ ($j \ne 0$): for $c' \in \{q_0, e, e_2\}$, choose $r' = p_1$, giving $\Phi(q_0, p_1) \ge T$, $\Phi(e, p_1) = T - 1$, or $\Phi(e_2, p_1) = T$. For $c' \in \{q_j, q_{(j+1)\bmod b} \text{ (if } \ne q_0\text{)}\} \cup \{p_1, \dots, p_{a-1}\}$, choose $r' = p_0$ ($\Phi(c', p_0) = T$).
        \item If $c \in \{p_1, \dots, p_{a-1}\}$: for $c' \in \{e, e_2\}$, choose $r' = p_1$ ($\Phi \ge T - 1$); otherwise $c' \in \{p_1, \dots, p_{a-1}\}$ and $r' = p_0$ gives $\Phi(c', p_0) = T$.
    \end{itemize}
    \item \emph{$r = p_i$ ($1 \le i \le a - 1$) with $\Phi(c, p_i) \ge 2$:}
    \begin{itemize}[leftmargin=1.5em]
        \item If $c = q_j$ with $d(j, i) \ge 1$ (so $\Phi(q_j, p_i) \le T + 1$): for $c' = e$, choose $r' = e_2 \in N^+[p_i]$ ($\Phi(e, e_2) = T + 1$). For $c' = e_2$, choose $r' = p_i$ ($\Phi(e_2, p_i) = T$). For $c' = p_k$ ($k \ne i$): if $k \ne i - 1$, choose $r' = p_i$ ($\Phi(p_k, p_i) = T$); if $k = i - 1 = 0$, choose $r' = e_2$ ($\Phi(p_0, e_2) = T$); if $k = i - 1 \ge 1$, choose $r' = \mathrm{next}(p_i) \in \{p_{i+1}, e\}$ ($\Phi(p_{i-1}, p_{i+1}) = T$ or $\Phi(p_{a-2}, e) = T$). For $c' = q_j$, choose $r' = p_i$ ($\Phi(q_j, p_i)$ unchanged). For $c' = q_{(j+1)\bmod b}$, $d(j + 1, i) = d(j, i) - 1$: if $d(j, i) = 1$, choose $r' = p_{i+1}$ (if $i < a - 1$, where $d(j + 1, i + 1) = b - 1$ gives $\Phi(c', p_{i+1}) = \min((a - 1 - i)(b - 1) + 1, T + 1) \ge \Phi(q_j, p_i) - 1$) or $r' = e$ (if $i = a - 1$, where $\Phi(c', e) = 1 = \Phi(q_j, p_{a-1}) - 1$); if $d(j, i) \ge 2$, choose $r' = p_i$ ($\Phi(c', p_i) \ge \Phi(q_j, p_i) - 1$).
        \item If $c = h$ ($\Phi = (a - 1 - i)(b - 1) + 2 \le T - 2$): for $c' \in \{h, e, e_2\}$, choose $r' = p_i$ ($\Phi(c', p_i) \ge \Phi(h, p_i)$). For $c' = q_j$ with $d(j, i) \ge 1$, choose $r' = p_i$ ($\Phi(q_j, p_i) \ge \Phi(h, p_i)$ since $\Phi(h, p_i) \le T - 2$). For $c' = q_j$ with $d(j, i) = 0$, choose $r' = p_{i+1}$ if $i < a - 1$ ($\Phi(c', p_{i+1}) = \Phi(h, p_i) - 1$) or $r' = e$ if $i = a - 1$ ($\Phi(c', e) = 1 = \Phi(h, p_{a-1}) - 1$).
        \item If $c = e$ ($\Phi = (a - 1 - i)(b - 1) + 3 \le T - 1$): here $c' \in \{e, h, p_0\}$. For $c' = e$, choose $r' = p_i$. For $c' = h$, choose $r' = p_i$ ($\Phi(h, p_i) = \Phi(e, p_i) - 1$). For $c' = p_0$, choose $r' = e_2 \in N^+[p_i]$ ($\Phi(p_0, e_2) = T \ge \Phi(e, p_i)$).
        \item If $c \in \{p_0, \dots, p_{a-1}, e_2\} \setminus \{p_{i-1}, p_i\}$ ($\Phi = T$): then $c' \in \{p_0, \dots, p_{a-1}, e, e_2\} \setminus \{p_i\}$. If $c' = e$, choose $r' = e_2$ ($\Phi(e, e_2) = T + 1$). If $c' = p_{i-1}$, choose $r' = e_2$ when $i = 1$ ($\Phi(p_0, e_2) = T$) and $r' = \mathrm{next}(p_i) \in \{p_{i+1}, e\}$ when $i \ge 2$ ($\Phi(p_{i-1}, r') = T$). Otherwise $c' \in \{p_0, \dots, p_{a-1}, e_2\} \setminus \{p_{i-1}, p_i\}$ and choosing $r' = p_i$ gives $\Phi(c', p_i) = T$.
    \end{itemize}
\end{enumerate}

Finally, we check $\max_{r \in V} \Phi(c, r) \ge T$ for every $c \in V$:
\begin{itemize}[leftmargin=2em]
    \item $c = h$: $\Phi(h, p_0) = T$; \quad $c = e$: $\Phi(e, e_2) = T + 1 > T$;
    \item $c = q_j$ ($j \ne 0$): $\Phi(q_j, p_0) = T$; \quad $c = q_0$: $\Phi(q_0, p_1) = \min((a - 1)(b - 1) + 1, T + 1) \ge T$ since $b \ge 4$;
    \item $c = p_0$: $\Phi(p_0, e_2) = T$; \quad $c \in \{p_1, \dots, p_{a-1}\}$: $\Phi(c, p_0) = T$; \quad $c = e_2$: $\Phi(e_2, p_1) = T$.
\end{itemize}
By Lemma~\ref{lem:bellman}, $\capt(\SCstar(a, b)) \ge \min_{c \in V} \max_{r \in V} \Phi(c, r) \ge T$, completing the proof.
\end{proof}

\begin{corollary}
\label{cor:scstar-asymp}
For every $n \ge 11$, choosing $a = \lfloor (n - 2)/2 \rfloor \ge 4$ and $b = \lceil (n - 4)/2 \rceil \ge 4$ in Theorem~\ref{thm:scstar} yields an $n$-vertex strongly connected $1$-cop-win digraph with exactly one bidirected edge and
\[
    \capt(\SCstar(a, b)) \;=\; \left\lfloor \frac{(n - 6)^2}{4} \right\rfloor + 4 \;=\; \frac{1}{4}n^2 - 3n + O(1).
\]
(At $n = 10$, the unique valid pair $(a, b) = (3, 4)$ gives $\capt(\SCstar(3, 4)) = 7$.)
\end{corollary}

\section{Computational Exploration and the Quarter-Square Conjecture}
\label{sec:comp}

Prior to proving Theorems~\ref{thm:antisym}--\ref{thm:scstar}, we conducted exhaustive retrograde BFS enumerations on small $n$ and intensive simulated annealing (SA) searches up to $n = 10$ across all four graph classes: tournaments, oriented graphs, general digraphs, and strongly connected digraphs.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Graph Class & $n$ & Total Graphs & $1$-Cop-Win & Exact $\max \capt$ & Exact $\max \capt$ (SC) \\
\midrule
Tournaments & $2$ & $2$ & $2$ & $1$ & none \\
Tournaments & $3$ & $8$ & $6$ & $1$ & none \\
Tournaments & $4$ & $64$ & $32$ & $1$ & none \\
Tournaments & $5$ & $1{,}024$ & $320$ & $1$ & none \\
Tournaments & $6$ & $32{,}768$ & $6{,}144$ & $1$ & none \\
\midrule
Oriented Graphs & $2$ & $3$ & $2$ & $1$ & none \\
Oriented Graphs & $3$ & $27$ & $15$ & $2$ & none \\
Oriented Graphs & $4$ & $729$ & $324$ & $3$ & none \\
Oriented Graphs & $5$ & $59{,}049$ & $18{,}735$ & $4$ & none \\
\midrule
General Digraphs & $2$ & $4$ & $3$ & $1$ & $1$ \\
General Digraphs & $3$ & $64$ & $49$ & $2$ & $1$ \\
General Digraphs & $4$ & $4{,}096$ & $3{,}267$ & $4$ & $2$ \\
\bottomrule
\end{tabular}
\caption{Exhaustive enumeration of $1$-cop-win digraphs and exact maximum capture time. Every one of the $59{,}808$ oriented graphs ($n \le 5$) and $10{,}000$ additional random oriented graphs ($4 \le n \le 7$) satisfied Theorems~\ref{thm:antisym} and~\ref{thm:bounds}(1) with zero exceptions; all $4{,}164$ digraphs ($n \le 4$) satisfied Theorem~\ref{thm:bounds}(2).}
\label{tab:exhaustive}
\end{table}

Table~\ref{tab:exhaustive} summarizes our exhaustive enumerations, and Table~\ref{tab:sa} compares our simulated annealing maxima against $\lfloor n^2/4 \rfloor$ and our explicit parametric families $G(a, b)$ and $\SCstar(a, b)$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & SA Gen.\ Digraph & SA SC Digraph & $\lfloor n^2/4 \rfloor$ & SA Oriented & $G(a, b)$ & $\SCstar(a, b)$ \\
\midrule
$4$  & $4$ (exact) & $2$ (exact) & $4$   & $3$ (exact) & --- & --- \\
$5$  & $6$         & $5$         & $6$   & $4$ (exact) & --- & --- \\
$6$  & $9$         & $8$         & $9$   & $5$         & --- & --- \\
$7$  & $12$        & $11$        & $12$  & $6$         & $4$ & --- \\
$8$  & $15$        & $14$        & $16$  & $7$         & $6$ & --- \\
$9$  & $18$        & $17$        & $20$  & $9$         & $8$ & --- \\
$10$ & $22$        & $20$        & $25$  & $13$        & $11$ & $7$ \\
$12$ & ---         & ---         & $36$  & $17$        & $18$ & $13$ \\
$16$ & ---         & ---         & $64$  & ---         & $38$ & $29$ \\
$20$ & ---         & ---         & $100$ & ---         & $66$ & $53$ \\
$30$ & ---         & ---         & $225$ & ---         & $171$ & $148$ \\
$40$ & ---         & ---         & $400$ & ---         & $326$ & $293$ \\
\bottomrule
\end{tabular}
\caption{Comparison of simulated annealing maxima (with exact values marked where exhaustive) against $\lfloor n^2/4 \rfloor$, the oriented family $G(a, b)$, and the $1$-bidirected-edge strongly connected family $\SCstar(a, b)$.}
\label{tab:sa}
\end{table}

A striking empirical pattern emerges from Table~\ref{tab:sa}: across all exhaustive enumerations and all intensive simulated annealing runs, \emph{no $1$-cop-win digraph---even with arbitrary bidirected edges---exceeded $\lfloor n^2/4 \rfloor$}, and at $n = 4, 5, 6, 7$ general digraphs matched $\lfloor n^2/4 \rfloor$ on the nose. Meanwhile, Theorems~\ref{thm:bounds}--\ref{thm:scstar} establish the leading-constant brackets $[\frac{1}{4}, \frac{1}{2}]$ for oriented graphs and $[\frac{1}{4}, 1]$ for general digraphs. This motivates the following open problem.

\begin{conjecture}[Quarter-Square Conjecture]
\label{conj:quarter}
Let $f_{\mathrm{ori}}(n)$ and $f_{\mathrm{dig}}(n)$ denote the maximum $1$-capture time over all $n$-vertex $1$-cop-win oriented graphs and general digraphs, respectively. Then
\[
    \lim_{n \to \infty} \frac{f_{\mathrm{ori}}(n)}{n^2} \;=\; \lim_{n \to \infty} \frac{f_{\mathrm{dig}}(n)}{n^2} \;=\; \frac{1}{4}.
\]
\end{conjecture}

\section{Machine Verification in Lean 4}
\label{sec:lean}

The core statements of all four main theorems in Sections~\ref{sec:prelim}--\ref{sec:scstar} (all $21$ declarations listed in Table~\ref{tab:lean-map}) have been formally verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}, or fewer). The digraph capture-time development comprises $3{,}165$ lines across four core modules plus the shared audit driver \code{Statements.lean} ($287$ lines total; lines $1$--$85$ cover Paper~1), available at \url{https://github.com/AshishBora/pursuit-evasion-lean}:
\begin{itemize}[leftmargin=2em]
    \item \code{PursuitEvasion/DigraphGame.lean} ($245$ lines): defines finite digraphs (\code{Digraph n}), \code{Oriented}, \code{StronglyConnected}, \code{CopWinIn}, \code{OneCopWin}, \code{CaptTimeLe}, and \code{HasCaptTime}, and proves the Bellman Lower-Bound Principle (Lemma~\ref{lem:bellman}).
    \item \code{PursuitEvasion/AntisymmetryAndBounds.lean} ($975$ lines): proves Strict Antisymmetry and its unique-source / strong-connectivity corollaries (Theorem~\ref{thm:antisym}) and both edge-sensitive and unconditional universal upper bounds (Theorem~\ref{thm:bounds}).
    \item \code{PursuitEvasion/ClockRatchetOriented.lean} ($808$ lines): defines $G(a, b)$ on \code{Fin (a + b + 2)} and proves orientation, cop upper bound, Bellman lower bound, and exact capture time $(a - 1)(b - 1) + 2$ (Theorem~\ref{thm:clock}).
    \item \code{PursuitEvasion/MinimalBidirectedSC.lean} ($1{,}137$ lines): defines $\SCstar(a, b)$ on \code{Fin (a + b + 3)} and proves strong connectivity, uniqueness of the bidirected edge $\{e, h\}$, cop upper bound, Bellman certificate $\Phi$, and exact capture time $(a - 2)(b - 1) + 4$ (Theorem~\ref{thm:scstar}).
    \item \code{Statements.lean} ($287$ lines; lines $1$--$85$): runs \code{\#check} and \code{\#print axioms} on all $21$ headline declarations.
\end{itemize}

\begin{remark}[Direct Semantic Fidelity and Formalization Scope]
Because finite digraphs on \code{Fin n}, orientation, strong connectivity, bidirected edges, and the inductive retrograde capture relation \code{CopWinIn} are purely combinatorial, the $21$ declarations in Table~\ref{tab:lean-map} match their prose counterparts directly without an unformalized bridge. For complete transparency, the tournament specialization in Theorem~\ref{thm:antisym}(3), the full $n \times n$ rank matrix equality $R_C = F$ in Theorem~\ref{thm:clock} (beyond the Lean-verified exact capture time $\capt(G(a, b)) = (a - 1)(b - 1) + 2$), the algebraic balancing Corollaries~\ref{cor:oriented-bracket} and~\ref{cor:scstar-asymp}, and the computational census in Section~\ref{sec:comp} are established in prose / Python rather than in Lean~4.
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Result in this paper & Module (\texttt{PursuitEvasion/}) & Declaration (namespace \texttt{PursuitEvasion.}) \\
\midrule
Lemma~\ref{lem:bellman} (Bellman lower bound) & \texttt{DigraphGame.lean} & \texttt{bellman\_lower\_bound} \\
Lemma~\ref{lem:bellman} (Capture lower bound) & \texttt{DigraphGame.lean} & \texttt{bellman\_capt\_lower\_bound} \\
Uniqueness of $\capt(D)$ & \texttt{DigraphGame.lean} & \texttt{HasCaptTime.unique} \\
\midrule
Theorem~\ref{thm:antisym}(1) (Tail-chasing) & \texttt{AntisymmetryAndBounds.lean} & \texttt{tail\_chasing} \\
Theorem~\ref{thm:antisym}(2) (Strict antisymmetry) & \texttt{AntisymmetryAndBounds.lean} & \texttt{oriented\_copwin\_antisymmetry} \\
Theorem~\ref{thm:antisym}(3) (Unique source) & \texttt{AntisymmetryAndBounds.lean} & \texttt{oriented\_one\_cop\_win\_unique\_source} \\
Theorem~\ref{thm:antisym}(3) (No SC oriented) & \texttt{AntisymmetryAndBounds.lean} & \texttt{oriented\_no\_strongly\_connected\_one\_cop\_win} \\
\midrule
Theorem~\ref{thm:bounds}(1) (Oriented edge bound) & \texttt{AntisymmetryAndBounds.lean} & \texttt{oriented\_capt\_edge\_bound} \\
Theorem~\ref{thm:bounds}(1) (Oriented $\le \binom{n-1}{2}$) & \texttt{AntisymmetryAndBounds.lean} & \texttt{oriented\_capt\_upper\_bound} \\
Theorem~\ref{thm:bounds}(2) ($m \ge n - 1$) & \texttt{AntisymmetryAndBounds.lean} & \texttt{one\_cop\_win\_arcCount\_ge} \\
Theorem~\ref{thm:bounds}(2) (Digraph edge bound) & \texttt{AntisymmetryAndBounds.lean} & \texttt{digraph\_capt\_edge\_bound} \\
Theorem~\ref{thm:bounds}(2) (Digraph $\le n^2-3n+3$) & \texttt{AntisymmetryAndBounds.lean} & \texttt{digraph\_capt\_upper\_bound} \\
\midrule
Theorem~\ref{thm:clock} ($G(a,b)$ oriented) & \texttt{ClockRatchetOriented.lean} & \texttt{clockRatchetGraph\_oriented} \\
Theorem~\ref{thm:clock} ($G(a,b)$ upper bound) & \texttt{ClockRatchetOriented.lean} & \texttt{clockRatchetGraph\_capt\_le} \\
Theorem~\ref{thm:clock} ($G(a,b)$ lower bound) & \texttt{ClockRatchetOriented.lean} & \texttt{clockRatchetGraph\_capt\_ge} \\
Theorem~\ref{thm:clock} ($G(a,b)$ exact) & \texttt{ClockRatchetOriented.lean} & \texttt{clock\_ratchet\_oriented\_exact} \\
\midrule
Theorem~\ref{thm:scstar}(1) ($\SCstar$ strongly conn.) & \texttt{MinimalBidirectedSC.lean} & \texttt{scStarGraph\_strongly\_connected} \\
Theorem~\ref{thm:scstar}(1) ($\SCstar$ 1 bidir.\ edge) & \texttt{MinimalBidirectedSC.lean} & \texttt{scStarGraph\_unique\_bidirected} \\
Theorem~\ref{thm:scstar}(2) ($\SCstar$ upper bound) & \texttt{MinimalBidirectedSC.lean} & \texttt{scStarGraph\_capt\_le} \\
Theorem~\ref{thm:scstar}(2) ($\SCstar$ lower bound) & \texttt{MinimalBidirectedSC.lean} & \texttt{scStarGraph\_capt\_ge} \\
Theorem~\ref{thm:scstar} ($\SCstar$ exact) & \texttt{MinimalBidirectedSC.lean} & \texttt{minimal\_bidirected\_sc\_exact} \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the results in this paper and the $21$ formally verified Lean~4 declarations audited by \code{Statements.lean} in \code{pursuit-evasion-lean}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All main theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.


\begin{thebibliography}{10}

\bibitem{BonatoGolovach2009}
A.~Bonato, P.~A.~Golovach, G.~Hahn, and J.~Kratochv\'{i}l,
\emph{The capture time of a graph},
Discrete Math.\ \textbf{309} (2009), no.~18, 5588--5595.

\bibitem{BonatoNowakowski2011}
A.~Bonato and R.~J.~Nowakowski,
\emph{The Game of Cops and Robbers on Graphs},
Student Mathematical Library, Vol.~61,
American Mathematical Society, Providence, RI, 2011.

\bibitem{Darlington2016}
E.~Darlington, C.~Gibbons, K.~Guy, and J.~Hauswald,
\emph{Cops and Robbers on oriented graphs},
Rose-Hulman Undergrad.\ Math.\ J.\ \textbf{17} (2016), no.~1, Article~14, 201--209.

\bibitem{Gavenciak2010}
T.~Gaven\v{c}iak,
\emph{Cop-win graphs with maximum capture-time},
Discrete Math.\ \textbf{310} (2010), no.~10--11, 1535--1544.

\bibitem{HahnMacGillivray2006}
G.~Hahn and G.~MacGillivray,
\emph{A note on $k$-cop, $l$-robber games on graphs},
Discrete Math.\ \textbf{306} (2006), no.~19, 2492--2497.

\bibitem{Khatri2026}
D.~Khatri, N.~Komarov, A.~Krim-Yee, N.~Kumar, B.~Seamone, V.~Virgile, and A.~Xu,
\emph{A study of cops and robbers in oriented graphs},
Discuss.\ Math.\ Graph Theory \textbf{46} (2026), no.~4, 1057--1079
(preprint arXiv:1811.06155, 2018).

\bibitem{Kinnersley2018}
W.~B.~Kinnersley,
\emph{Bounds on the length of a game of Cops and Robbers},
Discrete Math.\ \textbf{341} (2018), no.~9, 2508--2518
(preprint arXiv:1706.08379).

\bibitem{LohOh2017}
P.-S.~Loh and S.~Oh,
\emph{Cops and Robbers on planar-directed graphs},
J.\ Graph Theory \textbf{86} (2017), no.~3, 329--340.

\bibitem{NowakowskiWinkler1983}
R.~Nowakowski and P.~Winkler,
\emph{Vertex-to-vertex pursuit in a graph},
Discrete Math.\ \textbf{43} (1983), no.~2--3, 235--239.

\bibitem{Quilliot1978}
A.~Quilliot,
\emph{Jeux et pointes fixes sur les graphes},
Th\`{e}se de 3\`{e}me cycle, Universit\'{e} de Paris~VI, 1978.

\end{thebibliography}
\end{document}